\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[a4paper,headheight=14pt,margin=30mm,top=27.7mm,bottom=27.7mm,headsep=15pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\ol}{\overline}
\newcommand{\hZ}{\widehat{\Z}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\perf}{\mathrm{perf}}
\newcommand{\kk}{\overline{\mathbf F}_p}
\newcommand{\GG}{\mathcal G}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Emb}{Emb}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Inn}{Inn}
\hypersetup{
  pdftitle={The Hom form of birational anabelian geometry for finitely generated fields},
  pdfauthor={Sihan Chen},
  pdfsubject={Absolute Galois groups of finitely generated fields},
  pdfkeywords={Birational anabelian geometry, absolute Galois groups, open homomorphisms, finitely generated fields, positive characteristic, Kummer theory, prosolvable quotients}}
\title[Birational Hom over finitely generated fields]{The Hom form of birational anabelian geometry
  for~finitely~generated~fields}
\author{Sihan Chen}
\email{3565586261@qq.com}
\date{29 December 2026, revised 2 January 2027}

\begin{document}
\begin{abstract}
For infinite fields $K,L$ finitely generated over $\F_p$, we
prove that continuous open homomorphisms $G_K\to G_L$ of
absolute Galois groups, up to conjugation in $G_L$, correspond
bijectively to embeddings $L^{\perf}\hookrightarrow K^{\perf}$
of perfections, up to integral powers of Frobenius. We also
treat maximal prosolvable quotients and Galois extensions with
solvably closed top fields.

When $L$ has transcendence degree one, we descend twisted
cohomology classes to a smooth open model of $K$ and restrict
them to complete intersection curves. A trace from an alteration
compares the morphisms obtained by the interpolation theorem
of the companion paper on curves over finite fields. For general
$L$, geometric Kummer characters show that the embeddings of
one-variable subfields agree on constants up to integral powers
of Frobenius. We also rule out open homomorphisms of absolute
Galois groups in unequal characteristics and give an alternative
reduction to number fields in Tsujimura's characteristic-zero
theorem.
\end{abstract}
\maketitle

\section{Introduction and main results}
The birational Hom conjecture asks whether every open
homomorphism of absolute Galois groups arises from a field
embedding. Since purely inseparable extensions preserve the
absolute Galois group, we work with perfections.

For each field $K$ fix an algebraic closure $\ol K$ and put
$G_K=\Gal(\ol K/K)$ and $K^\perf=\ol K^{G_K}$.
We take all homomorphisms of profinite groups to be continuous.
An embedding $j$ induces a homomorphism $\alpha$ if
\begin{equation}\label{equiv}
              \gamma j=j\alpha(\gamma)
              \qquad\text{for every }\gamma\text{ in the source group}.
\end{equation}
In characteristic $p>0$ write $\Phi$ for absolute $p$-power
Frobenius on perfect fields. The notation $\langle\Phi\rangle$
means its \emph{integral} powers. In characteristic zero this
group is trivial.

\begin{theorem}\label{absolute}
Let $K,L$ be infinite fields finitely generated over their prime
fields. Every open homomorphism $G_K\to G_L$ is induced by an
embedding $\ol L\hookrightarrow\ol K$, unique up to
$\langle\Phi\rangle$. In particular the natural map
\[
    \Emb(L^\perf,K^\perf)/\langle\Phi\rangle
       \longrightarrow
    \Hom_{\rm open}(G_K,G_L)/\Inn(G_L)
\]
is a bijection. Both sides are empty for different characteristics.
\end{theorem}

For example, the substitution $(x,y)\mapsto(x^p,y)$ on
$\F_p(x,y)$ induces an isomorphism of absolute Galois groups.
No integral power of absolute Frobenius turns this substitution
into a separable embedding into the original field.

Theorem~\ref{absolute} gives the Hom correspondence formulated by
Sa\"idi and Tamagawa \cite[pp.~131--133]{ST11}. Tsujimura
\cite[Theorem~A and Remark~3.5.2]{Tsu} proved the bijection in
characteristic zero and raised the question in positive
characteristic. In the latter case the argument extends to
Galois towers with solvably closed top fields.

\begin{theorem}\label{towers}
Let $K,L$ be as in Theorem~\ref{absolute}, both of characteristic
$p>0$. Let $A/K,B/L$ be Galois, with $A,B$ solvably closed, i.e.,
having no nontrivial finite solvable Galois extensions.
Every open homomorphism
\[
                \Gal(A/K)\longrightarrow \Gal(B/L)
\]
is induced by an embedding $B^\perf\hookrightarrow A^\perf$,
unique up to $\langle\Phi\rangle$. Its restriction sends $L^\perf$
into $K^\perf$. The bijection of Theorem~\ref{absolute} also holds
for the maximal prosolvable quotients in this characteristic.
\end{theorem}

\subsection*{Earlier work}
The isomorphism theorem is due to Neukirch \cite{Neu,NeuB}
and Uchida \cite{U76,U77} for global fields and to Pop
\cite{Pop,Pop02} in higher transcendence degree.
In characteristic zero, Mochizuki \cite[Theorem~17.1]{M}
proved the relative Hom theorem over sub-$p$-adic fields.
For number fields, Hoshi \cite{Hoshi,Hoshi2} studied the
cyclotomic criterion and reductions for open homomorphisms.
OpenAI \cite[Theorem~1.1]{OpenAI} proved the unrestricted number
field theorem for solvably closed towers. Tsujimura
\cite[Theorems~2.7 and 3.5]{Tsu} showed that open homomorphisms
preserve the constant-field quotients and combined these inputs
to prove the absolute result for all finitely generated fields
of characteristic zero. Section~\ref{zero} gives a reduction by
additive characters and passes from conjugacy classes to
specified homomorphisms.

For global function fields, Sa\"idi and Tamagawa proved the
rigid and the proper inertia-rigid cases
\cite[Theorems~3.4 and 4.8]{ST11}. The companion paper \cite{H}
treats unrestricted open homomorphisms in transcendence degree
one. The interpolation in that paper builds on Goel
\cite[Theorem~B]{Goel} and \cite[Lemmas~2.1 and A.2]{GoelPV}.
Goel \cite[Theorems~1.1 and 1.2]{GoelMeta} recovers the
isomorphism class of a global function field from its maximal
metabelian Galois group. In Theorem~\ref{towers} we recover
an embedding inducing the specified homomorphism. The proof
uses finite solvable extensions without a bound on their
derived length.

\subsection*{The argument in positive characteristic}
Suppose first that $L$ has transcendence degree one. A closed
curve in a higher-dimensional model of $K$ misses the generic
point of the model. To apply the results of \cite{H} to such
a curve, we first descend characters and twisted cohomology
classes from the generic point to a smooth open subset.
In Sections~\ref{models} and~\ref{spectral} we restrict these
classes to complete intersection curves. The comparison of
Frobenius spectra and interpolation on symmetric powers
give morphisms from these curves to the smooth projective
model of $L$.

The trace in Section~\ref{trace} produces a single rational
map to the target Jacobian. Comparing its restrictions with
the morphisms on the curves, simultaneously at several primes,
determines the action on constants. Sections~\ref{global}
and~\ref{levels} recover the field embedding at each finite
level. For general $L$, Section~\ref{patch} compares the actions
on constants for one-variable subfields modulo integral powers
of Frobenius. Once the actions agree, the embeddings assemble
into a field homomorphism. This step is related to the Kummer
argument of Corry and Pop \cite{CP} in the relative pro-$p$
setting.

Throughout the proof we reduce to surjections by replacing $L$
with the fixed field of the open image in its separable closure,
or in $B$ in Theorem~\ref{towers}. This finite separable
extension leaves the top field unchanged.

\section{Additive characters and characteristic zero}\label{zero}

Additive characters distinguish the characteristics of the
two fields and detect the constant-field quotient in
characteristic zero. We also use them in the proof of
Proposition~\ref{degaway}. The finiteness assertion for a
smooth proper model follows alternatively from geometric
class field theory \cite[Theorem~2]{KL}.

For a profinite group $P$ write
$X_t(P)=\Hom_{\rm cont}(P,\Q_t)$, with additive coefficients.
If $D$ is finitely generated let $d$ be the algebraic closure
of its prime field in $D$.

\begin{lemma}\label{chars}
If $t\ne\operatorname{char}D$, inflation gives an isomorphism
$X_t(G_d)\simeq X_t(G_D)$. If $D$ is infinite of characteristic
$p>0$, then $X_p(G_D)$ is infinite dimensional.
\end{lemma}
\begin{proof}
The assertion about inflation is immediate in dimension zero.
Otherwise take a smooth projective alteration of a projective
model over $\ol d$ \cite[Theorem~4.1]{dJ}. The alteration and the map descend to a finite extension $d'/d$.
Denote the resulting smooth projective geometrically integral
variety by $Z/d'$. Restrict the character first to $G_{d'(Z)}$
and then to the absolute Galois group of $\ol d(Z)$. We may
use any extension of the embedding of function fields to
algebraic closures, since the character is invariant under
conjugation.
At each geometric prime divisor its restriction to inertia
factors through $\Z_t(1)$. The divisor is defined over a finite
extension of $d$, where the cyclotomic character still has
infinite image. After this extension the decomposition group
maps onto the Galois group of the constants, since the divisor
is geometrically integral there. Its conjugation action on
the tame $t$-component is cyclotomic. Invariance thus forces
the restriction to vanish. Here and below we use the
tame inertia description for a discrete valuation, also with
imperfect residue field \cite[Tag 0BUB]{Stacks}.

The image of the character is compact. Reduction modulo open
subgroups and purity of the branch locus \cite[Tag 0BMB]{Stacks}
give a class on $Z_{\ol d}$ fixed by $G_{d'}$. At a finite
place of good reduction of residue characteristic different
from $t$, or over the finite field itself, geometric Frobenius
has weight one on $H^1(Z_{\ol d},\Q_t)$ by smooth proper
base change and \cite[Th\'eor\`eme~3.3.1]{WeilII}, so this
class vanishes.
The image of $G_{\ol d(Z)}$ in $G_{\ol dD}$ is open, even if the
finite extension has an inseparable part. A character vanishing
on an open subgroup has finite image, hence is zero in $\Q_t$.
The exact sequence of constants gives the first assertion.

For the second, at a discrete divisorial valuation choose
$z\in D$ with valuation $-1$. The classes of $z^n$ for $n>0$
prime to $p$ are independent modulo $\wp D$, where
$\wp x=x^p-x$, by their pole orders. The corresponding
Artin--Schreier characters lift to $\Z_p$ since
$H^2(G_D,\F_p)=0$ by the Artin--Schreier sequence and additive
Hilbert 90 in all positive degrees (the normal basis theorem).
Indeed the vanishing lifts a character successively through
$\Z/p^{a+1}\to\Z/p^a$. Any finite set of these lifts is independent
over $\Q_p$, by clearing denominators and reducing modulo $p$.
\end{proof}

For a number field $d$, class field theory gives
$\dim X_t(G_d)<\infty$ and $\dim X_t(G_d)\ge r_2(d)+1$,
where $r_2$ counts complex places. We recall also the following
faithfulness observation from \cite[Proposition~3.3]{OpenAI}.
For a totally imaginary finite Galois extension $M/\Q$,
$R=\Gal(M/\Q)$ acts faithfully on $X_t(G_M)$. Indeed the
local unit spaces at $t$ together give the regular representation
by logarithms and the normal basis theorem. The image of the
global units is a quotient of
$\Q_t[R/\langle c\rangle]$ minus the trivial summand, by
Dirichlet's theorem, with $c$ complex conjugation. Dualizing
the quotient of local units by this image gives the character
space by class field theory. It contains
$\operatorname{Ind}_{\langle c\rangle}^R\mathrm{sign}$, already
faithful by the action on the vector supported on $\langle c\rangle$.

Suppose $\alpha:G_K\twoheadrightarrow G_L$. If $L$ has
characteristic $p>0$ different from that of $K$, use
Lemma~\ref{chars} at $p$ and injectivity of pullback. If only
$K$ has positive characteristic, first adjoin $\sqrt{-1}$ to
$L$ and pass to the inverse image on the source. At any other
prime $t$ the target character dimension is now at least two
and the source dimension is one. This excludes unequal
characteristics.

Suppose now that both characteristics are zero. Let $k,l$ be
the fields of constants of $K,L$. Compose $\alpha$ with the
map to $G_l$, obtaining $\eta$. We claim that
$\eta(G_{\ol k K})=1$. For each finite Galois $M/\Q$ containing
$l$ and $\sqrt{-1}$, let $G_{K'}=\eta^{-1}G_M$.
Every character in $X_t(G_M)$ pulls back to a character of
$G_{K'}$ coming from the constants of $K'$ by Lemma~\ref{chars}.
Although $G_{\ol k K}$ need not yet be contained in $G_{K'}$, it
normalizes $G_{K'}$ by normality of $M/l$ and acts trivially on
its quotient obtained by restriction to $\ol k$. Thus it fixes
every pullback. Since $\eta|_{G_{K'}}$ is surjective, the
pullback is injective and is equivariant for conjugation.
Faithfulness gives $\eta(G_{\ol k K})\subset G_M$ for every $M$,
as claimed.

The number field theorem used now is the combination of the
cyclotomic criterion of Hoshi \cite{Hoshi} and the proof of
automatic compatibility in \cite{OpenAI}. By \cite[Theorem~1.1]{OpenAI}, the resulting
surjection $G_k\to G_l$ comes from a unique equivariant embedding
$\ol l\hookrightarrow\ol k$. This embedding is onto since both
fields are algebraic closures of $\Q$. Surjectivity of the
homomorphism identifies $l$ with $k$. If $L=l$, this finishes
the proof. If $K=k$, the composite to $G_l$ is an isomorphism,
so $G_{\ol l L}=1$, impossible in positive transcendence degree
by a divisorial valuation and Kummer theory.

In the remaining case $K,L$ are regular function fields over
the same number field. By \cite[Theorem~17.1]{M} their open
homomorphism over $G_k$ comes from a unique $k$-embedding
$L\hookrightarrow K$, up to geometric inner conjugacy on the
group side. Extend it to algebraic closures with the specified
action on constants, possible by regularity, and adjust by this conjugacy to realize $\alpha$ itself. For
uniqueness apply the same argument at every finite extension
$L'/L$ in $\ol L$ with source subgroup $\alpha^{-1}G_{L'}$.
Writing $K'$ for the corresponding finite level, the induced
map $G_{K'}\to G_{L'}$ is again surjective. Any two equivariant
embeddings agree on the algebraic closures of the constants by
the number field result. They send $L'$ into $K'$ by
equivariance, and the constant fields of $L'$ and $K'$
correspond since $\alpha(G_{K'})=G_{L'}$. Relative uniqueness
therefore gives equality on $L'$. Taking the union proves the
assertion for specified homomorphisms in characteristic zero.

\section{Models, sections and the constant fields}\label{models}
From now on both characteristics are $p>0$. We use the notation
of Theorem~\ref{towers}, first with $\trdeg_{\F_p}L=1$. Put
\[
 \GG_K=\Gal(A/K),\quad \GG_L=\Gal(B/L),\quad
       \alpha:\GG_K\twoheadrightarrow\GG_L .
\]
Write $q_X=p^{a_X},q_Y=p^{a_Y}$ for the sizes of the constant
fields and $Y$ for the smooth projective curve of $L$ over its
constants. Fix identifications of the algebraic closures of the
constant fields with $\kk$. Let
$d_K,d_L$ denote degree maps to $\hZ$ normalized by arithmetic
Frobenius of the respective constant fields. Write
$\Delta_K,\Delta_L$ for their kernels. We use the same notation
at finite levels, retaining $A,B$ as the top fields.

We record a stability property of the towers. If $K\subset K'
\subset A$ is finite over $K$ and $D/K'$ is finite solvable
Galois in a common algebraic closure, then $DA/A$ has group
a subgroup of $\Gal(D/K')$. Hence $DA=A$ and $D\subset A$.
The same proof works over $\kk K'$ once the constants have
been adjoined, and applies on the target as well. In particular all constants are
available. The same argument over geometric function fields
shows that geometric abelianizations and first cohomology with
finite order rank-one twists are unchanged on these towers.
Indeed a cocycle modulo a power of a coefficient prime is
encoded by a homomorphism to a finite additive group extended
by a cyclic group. This is a solvable group. Pass to the limit
on a stable lattice and then invert the coefficient prime.
We will inflate to full absolute Galois groups whenever we use
valuations or change the source by an alteration.

\subsection{Sections of the source}
Let $X$ be a normal geometrically integral projective model of
$K$ over its constants and $S\subset X$ a smooth open with
complement of codimension at least two. We allow shrinking
subject to this condition. Write $d=\dim X$. In dimension one
take $C=S=X$. Otherwise take a smooth complete intersection
curve $C$ in $S$ cut out by $d-1$ hyperplanes in a projective
embedding of $X$, possibly after a Veronese embedding and a
finite constant extension.

\begin{lemma}\label{cut}
Such curves exist over extensions of degree prime to $p$.
Every such $C$ is geometrically connected, and
\[
                 \pi_1(C_{\kk})\twoheadrightarrow\pi_1(S_{\kk}).
\]
Over $\kk$ one can require $C$ to pass through any given finite
set of distinct points of $S$ with prescribed tangent lines if the
embedding is sufficiently positive.
\end{lemma}
\begin{proof}
For each connected finite \'etale cover of $S_{\kk}$ take
the normalization of $X_{\kk}$ in its function field.
This is an integral projective variety finite over $X_{\kk}$.
The inverse image of the linear section is connected by
Fulton--Hansen connectedness \cite{FH}, applied to the product
of the normalization and the linear subspace mapping to the
product of two copies of projective space. The sum of the
dimensions of the two images exceeds the ambient dimension by
one. This proves both connectedness assertions.

For $d=1$ the assertions follow by taking $X$ itself.
For $d\ge2$ the excluded locus has dimension at most $d-2$.
General hyperplanes therefore avoid it in their common
intersection and give smooth intersection on $S$ by Bertini.
The union of all extensions of degree prime to $p$ is infinite,
so the resulting open set in the parameter space has a point
there. With prescribed points, hypersurfaces of sufficiently
high degree through the points separate first jets off the base
locus and allow arbitrary first derivatives at the points.
For the tangent condition prescribe $d-1$ covectors cutting
out the specified line at each point. In the affine system
with these prescribed jets, variations vanishing to order two
at the given points still separate first jets elsewhere.
Indeed at any other point multiply sections separating jets
by a product of squared linear forms vanishing at the given
points and nonzero at the other point. The same system has no base points
on the excluded locus. Bertini off the base locus and the
chosen differentials at the base points prove the assertion.
All finite collections of geometric data here descend to a
finite extension, whose degree need not be prime to $p$ in
the prescribed-point assertion.
\end{proof}

Here is the inertia argument used in several places. A functional
on the geometric Galois group transforming under conjugation by
an arithmetic Frobenius lift $F$ with eigenvalue $\mu$, in
the convention $\ell(F\gamma F^{-1})=\mu\ell(\gamma)$,
kills inertia
at any geometric prime divisor unless $\mu$ is the field size
times a root of unity. Indeed one can use a lift inside its
decomposition group of a positive power fixing the divisor.
The tame $t$-component, $t\ne p$, is $\Z_t(1)$, and wild
inertia is pro-$p$. For this assertion one first uses the valuation on the
arithmetic field below the geometric divisor. Its residue field
has a finite field of constants of some degree $b$, and the
residue Galois group surjects onto the Galois group of those
constants. The decomposition exact sequence in
\cite[Tag~0BUB]{Stacks} supplies a lift of $F^b$.
The valuation inertia fixes all constants and agrees with
geometric inertia at the chosen prolongation, since constant
extensions are unramified. These assertions also hold for an
imperfect residue field. A different lift of the same power
acts identically on geometric abelianization. If every such
inertia group is killed, purity on $S_{\kk}$ gives factorization
through $\pi_1(S_{\kk})$, by reducing a compact lattice image
modulo open subgroups. Thus a nonzero functional of this kind
remains nonzero on $C$ by Lemma~\ref{cut}. If $C$ is defined
over an extension of degree $b$, $\mu^b$ occurs on $T_tJ_C$,
where $J_C$ is the Jacobian and we allow extension of
coefficients. We use the covariant Tate module throughout.

\subsection{Degree away from the characteristic}
Put $\hZ^{(p')}=\prod_{r\ne p}\Z_r$.
\begin{proposition}\label{degaway}
For a surjection as above,
\[
          (d_L\alpha)^{(p')}=(a_X/a_Y)d_K^{(p')},
                       \qquad a_X/a_Y\in p^{\Z}.
\]
\end{proposition}
\begin{proof}
Lemma~\ref{chars} first gives the equality with an unknown
multiplier $v\in(\hZ^{(p')})^\times$. We also denote by $v$
its lift with zero $p$-component.

After any finite extension of $L$ in $B$ with source replaced
by the inverse image subgroup, the new multiplier $v'$ satisfies
$b_Y v'=b_Xv$ away from $p$ for the two constant field degrees
$b_X,b_Y$. It therefore suffices to prove the formula upstairs.

Arrange that $J_Y$ have a Frobenius pair
$\lambda,\lambda'=q_Y/\lambda$ whose ratio has infinite order.
For example, extend constants to define an ordinary elliptic
curve and its separable quotient of degree two by $[-1]$.
Pull this cover of the line back along a separating function
on $Y$ and take a component. Its field is available in $B$
and the new curve maps nontrivially to the elliptic curve.
The ordinary eigenvalues give the required pair, also after
further constant extension. We keep the same notation for the
new data.

Let $c_0=1+p$ for odd $p$ and $c_0=5$ for $p=2$.
For large primes $t\equiv c_0\bmod p^3$, the $p$-part of
$|\GL_{2g_Y}(\F_t)|$ is bounded independently of $t$, by
the valuations of $t^j-1$ for $1\le j\le 2g_Y$. After one
further constant extension of $p$-power degree on the target
and passage to its inverse image, the pure $\Z_p$ in the
degree group acts trivially on $T_tJ_Y$ for all these $t$.
Indeed the kernel of reduction is pro-$t$.

Split the target degree by a lift of Frobenius and take
the quotient $T_tJ_Y\rtimes\hZ$ given by unramified geometric
abelianization. On $\alpha(\Delta_K)$ the first coordinate is
additive. Its image contains $(F_Y-1)T_tJ_Y$ since
$\alpha(\Delta_K)$ contains all commutators of $\GG_L$.
It intertwines source Frobenius with $F_Y^v$. Here $F_Y$ is the $q_Y$-power
Frobenius. The translation term in conjugation vanishes since
the degree of the conjugated element acts trivially.
Thus the map is rationally surjective.

For every embedding of the eigenvalues into $\ol\Q_t$ at
least one of $\lambda^v,(\lambda')^v$ is not $q_X$ times
a root of unity. Indeed their ratio remains of infinite
order by the $t$-adic logarithm on a sufficiently small open
subgroup, since $v_t$ is a unit. Choose an eigenfunctional
for such an eigenvalue. Applying the preceding inertia
argument with a single fixed section $C$ of constant degree
$b$ gives, at every such $t$ and embedding, some equality
\[
                   (\lambda_i^b)^v=\mu_j ,
\]
where $\lambda_i\in\{\lambda,\lambda'\}$ and the $\mu_j$
run through the Frobenius eigenvalues of $J_C$ over its
field of definition.

The use of simultaneous Kummer classes goes back to
Uchida \cite[Proposition~1]{U81} and its refinement in
\cite[\S5]{OpenAI}. Here we need the congruence at $p$ and the
alternative among pairs of eigenvalues in
\cite[Lemma~2.2]{H}. Apply that lemma to these
finitely many pairs in a common Galois number field $P$.
Under exactly the local equalities just obtained, the lemma
gives, for every $r\ne p$, a pair with
$v_r D(\lambda_i^b)=D(\mu_j)$ for every additive functional
invariant under inertia at a fixed place of $P$ over $p$.
Take $D=\operatorname{ord}_p N_{P/\Q}$. The Weil absolute
values give
\[
                  v_r\,b a_Y [P:\Q]/2=b a_X [P:\Q]/2 .
\]
This proves the formula. The unit condition away from $p$
gives the final assertion.
\end{proof}

\section{Twisted cohomology on complete intersection curves}
\label{spectral}
Suppose temporarily that the two fields of constants have
the same size $q$. Write $k=\F_q$, $k_m=\F_{q^m}$.
For $D=K,L$ put $P_D=d_D^{-1}(\Z_p)$ where $\Z_p$ is
supported at $p$ in $\hZ$. In this section $\alpha$ need
only satisfy
\begin{equation}\label{weak}
 (d_L\alpha)^{(p')}=d_K^{(p')},\qquad
 U:=\alpha(\Delta_K)\triangleleft P_L,\qquad P_L/U
 \ \text{pro-}p .
\end{equation}
Assume $h=g_Y\ge2$.
For $Z=C,Y$ and $t\ne p$ let $e_{Z,t}$
be the projector on $T_tJ_Z$ obtained by averaging over
the image of the pure $\Z_p$ acting by powers of $F_Z$.
This image is a finite $p$-group. We initially take $C$
over $k$, more generally allowing any smooth proper
geometrically connected curve in $S$ satisfying the surjection
of Lemma~\ref{cut}. Extending both constants by any common
degree prime to $p$ preserves \eqref{weak}, the subgroups
$P_D$ and the projectors.

\begin{lemma}\label{proj}
There are surjections
\[
 G_{\kk K}\longrightarrow\pi_1(S_{\kk})
           \xrightarrow{u_t^S} e_{Y,t}T_tJ_Y .
\]
Their composite factors through $\Delta_K$.
The induced map $u_t^C:T_tJ_C\to e_{Y,t}T_tJ_Y$
is surjective, intertwines Frobenius and satisfies
$u_t^C e_{C,t}=u_t^C$.
\end{lemma}
\begin{proof}
In the split quotient $T_tJ_Y\rtimes\hZ$ apply $e_{Y,t}$
to the first coordinate on $P_L$. This is a homomorphism,
independent of the splitting since a difference on a split copy
would be a homomorphism from $\Z_p$ to a pro-$t$ group.
Conjugation acts through the degree away from $p$.
Its restriction to $U$ is surjective by \eqref{weak}, since
the remaining quotient is both pro-$p$ and pro-$t$.
The composite on the geometric source is Frobenius equivariant.
At every divisor its restriction to inertia is zero by the
eigenvalue magnitudes $q$ and $\sqrt q$, as in Section~\ref{models}.
Purity gives the factorization and Lemma~\ref{cut}
the surjectivity on $C$. Equivariance gives the assertion about
$e_{C,t}$. Over the same constant field the pushforwards on the
Jacobians intertwine Frobenius projectors, hence also the
projected maps for compatible covers by splitting independence.
This remains so after simultaneous prime-to-$p$ extension of
constants.
\end{proof}

Let $u:J_C(\kk)\to J_Y(\kk)$ be obtained by tensoring the
$u_t^C$ with $\Q_t/\Z_t$ and putting zero on the $p$-primary
part. Choose rational divisors $E_C,E_Y$ of degree one.
For $m$ prime to $p$ set $Q=q^m$, $A_m=J_Y(k_m)$ and
$B_m=A_m/A_m[p^\infty]$, identified with the prime-to-$p$
summand. Use the Abel maps translated by the chosen divisors.

\begin{proposition}\label{compare}
For each nontrivial character $\chi$ of $B_m$ the Lang sheaf
on $Y_{k_m}$ gives a finite order rank-one sheaf on $C_{k_m}$,
geometrically nontrivial, whose geometric Frobenius trace at
$x\in C(k_{mj})$ over that field is
\[
  \chi\left(u\left(\left[\sum_{i=0}^{j-1}F_C^{mi}x-j E_C
                           \right]\right)+j b_m\right)
\]
for a single $b_m\in B_m$ independent of $\chi$.
The geometric Frobenius spectrum in twisted $H^1$ of $Y_{\kk}$
over $k_m$ is contained with multiplicities in that of $C_{\kk}$.
\end{proposition}
\begin{proof}
Since $p\nmid m$, \eqref{weak} maps the arithmetic subgroups
over $k_m$ into each other. The Lang isogeny $F_Y^m-1$
computes the geometric character on the $t$-part by the
quotient of $T_tJ_Y$ by $F_Y^m-1$. The identification with
the rational torsion subgroup is
$v\mapsto(F_Y^m-1)^{-1}v\bmod T_tJ_Y$.
The coinvariants are unchanged upon first applying $e_{Y,t}$,
since $m\hZ$ contains the pure $\Z_p$. The character on any
split copy of that $\Z_p$ is trivial. Thus by
Lemma~\ref{proj} the pulled back character kills divisorial
inertia and extends to $S_{k_m}$ by purity. For the purity assertion one can first inflate to the full
Galois group. The finite character is trivial on inertia at
every codimension-one point, so the normalization in its fixed
field is \'etale over the regular scheme $S_{k_m}$.
On $C$ its geometric character acts on degree-zero classes by
$\chi u$,
with the sign chosen to give the trace $\chi$ for geometric
Frobenius on $Y$.
The restriction is geometrically nontrivial
by surjectivity on the projected modules. Its remaining
constant character evaluated in degree one is multiplicative
in $\chi$, hence given by a single $b_m$ by finite duality.
The Lang formula on the source gives the displayed trace.

For clarity we give the cohomological comparison before
restricting to $C$. The two characteristic polynomials on
the proper curves are independent of the auxiliary coefficient
prime by the Euler products, with the character values
identified as algebraic numbers. Both sheaves have zero
geometric $H^0,H^2$ and pure first cohomology of weight one.
For an eigenvalue $\lambda$ on $Y$ choose a coefficient
prime $t\ne p$ and embedding by \cite[Lemma~3.4]{H} such
that the reduction of $\lambda$ is a unit of order prime to $p$.
This is applicable since $|\lambda|=\sqrt Q$.
On its entire generalized eigenspace the pure $\Z_p$ in the
degree group acts trivially. Indeed the scalar does so by the
choice of place, and the unipotent part has pro-$t$ closure.

Write $V$ for the resulting coefficient module and its
pullbacks. Inflation from the proper target embeds this
eigenspace into $H^1(\Delta_L,V)^{\Z_p}$. We have
\[
 H^1(\Delta_L,V)^{\Z_p}
  \simeq H^1(P_L,V)
  \lhook\joinrel\longrightarrow H^1(U,V)
  \lhook\joinrel\longrightarrow H^1(\Delta_K,V)
  \lhook\joinrel\longrightarrow H^1(G_{\kk K},V).
\]
For the restriction arrows one can use continuous cocycles
directly, as in the proof of \cite[Proposition~3.5]{H}.
If $N\triangleleft P_L$ is either $\Delta_L$ or $U$, then
$V^N=0$ by geometric nontriviality on the target and on the
source. For a $P_L/N$-invariant class represented by $z$ on
$N$, the relation
\[
             d\,z(d^{-1}nd)-z(n)=(n-1)w_d
                    \quad(n\in N,\ d\in P_L)
\]
gives a unique continuous extending cocycle $d\mapsto w_d$.
In fact one may solve for $w_d$ using a single $n$ acting by a
scalar other than one. This proves the first isomorphism and
the injectivity of restriction to $U$. The remaining arrows
are inflation. The coefficient field may be taken finite over
$\Q_t$ throughout.

To check Frobenius compatibility take a lift $g$ over $k_m$
on the source and use $\alpha(g)$, which normalizes $U$,
for the middle arrows. It differs from the corresponding
target lift by an element of $P_L$. That element acts by
inner conjugation with coefficients, hence trivially on $H^1(P_L,V)$.

At every geometric prime divisor of $S$ inertia acts
trivially on $V$. The restriction of a cocycle is therefore
a homomorphism on tame $\Z_t(1)$. For a geometric Frobenius
power of degree $b$ over $k_m$ in the decomposition group,
the eigenvalues on this Hom space have magnitude $Q^b$
since the coefficients have finite monodromy. This forces the
restriction of the generalized eigenspace of magnitude
$Q^{b/2}$ to vanish. The argument applies separately at
every divisor. To justify passage to the open variety, choose
a stable lattice containing the image of a given cocycle,
possible by compactness. Modulo each lattice power the pair
consisting of the cocycle and the character is a finite
homomorphism to a semidirect product, trivial on all inertia
groups in question. By purity this homomorphism factors through
$\pi_1(S_{\kk})$. The quotient is the same at every precision,
so the continuous cocycle itself factors through it. This puts
the entire generalized eigenspace in $H^1(S_{\kk},V)$.
Finally $H^1(S_{\kk},V)\to H^1(C_{\kk},V)$ is injective by
the fundamental group surjection and the description of
first cohomology by cocycles. Repeating this for each
eigenvalue proves the assertion.
\end{proof}

\begin{proposition}\label{slice}
Suppose $E_Y$ can be chosen with $(2h-2)E_Y\sim K_Y$
and $e_{Y,l}=1$ for some prime $l\ne p$. Then for one
nonconstant $k$-morphism $f:C\to Y$ and one $\beta\in\hZ$,
\[
                  u_t^C=F_Y^\beta e_{Y,t} f_{*t}
                         \qquad (t\ne p).
\]
Here $f_{*t}$ is induced by pushforward on Jacobians.
\end{proposition}

\begin{proof}
Put $g=g_C$, $c=(g-1)/(h-1)$, $R=\lceil 2c\rceil+1$.
For $p\nmid m$ the orders of $A_m[p^\infty]$ are bounded.
Indeed on the \'etale $p$-adic Tate module choose $a$ prime
to $p$ with $F_Y^a$ unipotent modulo $p$. The sum
$\sum_{i=0}^{m-1}F_Y^{ai}$ is invertible modulo $p$,
so the cokernels of $F_Y^{am}-1$ and $F_Y^a-1$ have the
same order. This bounds the order in question.

Consequently there are nontrivial characters of $B_m$ for
all sufficiently large such $m$, and Proposition~\ref{compare}
gives $g\ge h$ by comparing dimensions.

First suppose $h>R$ and $\operatorname{gon}_{\kk}(Y)>2R$.
In this case we need no assumption on $l$. Take a sequence
of $m$ prime to $p$ eventually divisible by every integer prime
to $p$. For $Z=C,Y$ write $s_j^Z(D)=[D-jE_Z]$ on the
$j$-th symmetric power. We have the canonical divisor
normalization, nonhyperellipticity, $R+1>c$, bounded
$p$-parts and, by Proposition~\ref{compare}, all the trace
and spectral conditions of \cite[Proposition~5.1]{H}.
It gives on a subsequence a fixed $1\le j\le R$ and elements
$z_m\in A_m[p^\infty]$ with $\gg Q^j$ distinct outputs
\[
  u(s_j^C(D))+j b_m+z_m\in s_j^Y(Y^{(j)})(k_m),
                   \qquad D\in C^{(j)}(k_m).
\]
The interpolation result \cite[Proposition~6.1]{H} then gives
a nonconstant geometric morphism $f:C_{\kk}\to Y_{\kk}$ and
$\beta\in\hZ$ such that $u=F_Y^\beta f_*$ on every divisible
subgroup consisting of points rational over all sufficiently
late fields of this subsequence. In particular, by passage from each torsion level to the
Tate module and using $u_t^C e_{C,t}=u_t^C$, we get
\[
               u_t^C=F_Y^\beta f_{*t}e_{C,t}.
\]
Indeed every point of
$(e_{C,t}T_tJ_C)\otimes \Q_t/\Z_t$ has orbit of order
prime to $p$. Thus $(F_Y f_*-f_*F_C)_t e_{C,t}=0$
for every $t\ne p$. By \cite[Lemma~7.2]{H} a geometric
homomorphism of Jacobians annihilating all these summands
vanishes. It follows that $f_*$ commutes with Frobenius.

We will use repeatedly that two nonconstant morphisms of
curves over $\kk$ to $Y_{\kk}$ with the same map on a single rational
Tate module agree. Faithfulness for homomorphisms of abelian
varieties shows that their Abel composites differ by translation.
The Abel image of $Y$ has trivial translation stabilizer on
geometric points. A stabilizing translation would induce a
finite order automorphism acting trivially on first cohomology,
so its quotient would have the same genus, impossible for
a nontrivial group by Riemann--Hurwitz. Comparing $f$ with
its conjugate now gives descent to $k$, and
$f_{*t}e_{C,t}=e_{Y,t}f_{*t}$.

For the general case take the pullback $Y'\to Y$ of
multiplication by $l^a$ along the Abel embedding.
It is geometrically connected since the Abel map induces
the full geometric abelian quotient modulo $l^a$.
Its degree is $N=l^{2ha}$. Its genus and gonality tend
to infinity by Riemann--Hurwitz and \cite[Lemma~7.4]{H}.
Over a constant extension of degree $b$ prime to $p$ we
may take the deck group constant since $e_{Y,l}=1$.
We can simultaneously arrange for $E_{Y'}$ with
$NE_{Y'}\sim\pi_Y^*E_Y$. Indeed the possible geometric
classes form a torsor of cardinality prime to $p$, so the
pure pro-$p$ subgroup fixes one, and rational Picard classes
over finite fields have rational divisor representatives.
This gives the required canonical divisor normalization by
the unramified genus formula.

Over $k_b$ pull the finite deck quotient back along $\alpha$.
On $P_L$ this quotient factors through the projected
$l$-coordinate modulo $l^a$, since the split $\Z_p$ has zero
image. Its restriction to geometric inertia at each divisor of the
source vanishes by Lemma~\ref{proj}. These are the arithmetic
inertia groups as well. Purity gives a finite \'etale cover
$S'\to S_{k_b}$ and hence $C'\to C_{k_b}$.
Both are geometrically connected by surjectivity on the
$l$-modules. The geometric fundamental group of $C'$ surjects
onto that of $S'$ by taking corresponding subgroups.
The normalization of $X_{k_b}$ in this cover is finite over
$X_{k_b}$, so its complement of $S'$ still has codimension
at least two. We use the version of the argument allowing a
curve surjective on geometric fundamental groups, since the
pullback of the section need not be a hyperplane section in a
chosen embedding of this normalization.

For the new function fields $K',L'$ we have
$P_{L'}=P_L\cap\GG_{L'}$ and
$\alpha(\Delta_{K'})=U\cap P_{L'}$. Thus \eqref{weak}
persists. The ratio $c$ is unchanged since both curves have
unramified degree $N$. For $a$ sufficiently large we can
apply the first case upstairs. Functoriality gives for the
resulting $f'$ and $\beta'$
\[
         u_t^C\pi_{C*t}
            = F_Y^{b\beta'} e_{Y,t}(\pi_Y f')_{*t}.
\]
At $l$ there is no projection, so $\pi_Y f'$ is invariant
under every source deck transformation by the uniqueness
just proved. Descend it to $f:C_{k_b}\to Y_{k_b}$.
The norm $\pi_{C*}$ is rationally surjective, so this gives
the desired identity with exponent $b\beta'$. Equivariance
at $l$ descends $f$ to $k$.
\end{proof}

\section{A trace on the source variety}\label{trace}
Fix a rational Abel embedding $i:Y\hookrightarrow J_Y$.
For a rational map $b:X_{\kk}\dashrightarrow J_Y$ write
$b_{*t}:G_{\kk K}\to T_tJ_Y$ for the induced homomorphism.
Equivalently it is the Kummer homomorphism of its generic
point over $\kk K$. It is additive in $b$ and kills constant
maps. We now suppress the inflation from $\Delta_K$ and
write $u_t$ for the composite in Lemma~\ref{proj}.

\begin{lemma}\label{tracelemma}
Assume \eqref{weak} and $h\ge2$. Let $I$ be a nonempty
set of primes $t\ne p$ with $e_{Y,t}=1$ for every $t\in I$.
Suppose on one sufficiently general complete intersection
section $C$ we have
\[
                  u_t^C=F_Y^\beta f_{*t} \qquad(t\in I)
\]
for one $\beta\in\hZ$ and one nonconstant $\kk$-morphism
$f:C_{\kk}\to Y_{\kk}$. Then there exist a rational
map $b:X_{\kk}\dashrightarrow J_Y$ and an integer $n>0$
such that
\begin{equation}\label{traceid}
                      b_{*t}=n F_Y^{-\beta}u_t\qquad(t\in I).
\end{equation}
The same assertion holds for the unprojected maps on all
$t\ne p$ when $\alpha$ is surjective and preserves degrees.
\end{lemma}
\begin{proof}
By \cite[Theorem~4.1]{dJ} choose an alteration
$\pi:Z\to X_{\kk}$ with $Z$ smooth, integral and projective.
Since $\kk$ is perfect, the same theorem allows us to take
$\pi$ generically \'etale. As $X$ is proper, the open
immersion into a projective regular variety in that theorem is
onto. In dimension one we may take the identity.
The alteration is finite flat over an open with complement of
codimension at least two.
Indeed positive-dimensional fibres over the generic point of
a divisor would fill the source by dimension, and finite
torsion-free modules over the local DVRs are free. We require
$C$ to lie in this open. This is the only additional generality
needed. The open can be chosen over the original constants by
removing the finitely many conjugates of the excluded set.

On the geometric function field of $Z$, the restrictions of
$u_t$ factor through $\pi_1(Z)$. We use the full absolute
Galois group of $\kk(Z)$ here. The extension $\kk(Z)/\kk K$
need not be a subextension of the given tower.
For this assertion we reapply the inertia argument at \emph{all}
divisors of $Z$, including exceptional divisors. Over a finite
field of definition of $Z,\pi$ and the relevant divisor, the
map on Galois groups intertwines a power of Frobenius with
the same power on the target module, so the two magnitudes
are still distinct. In the unprojected case one uses ordinary
geometric abelianization on the target, whose Frobenius
equivariance follows directly from preservation of degrees.
Purity gives the assertion in both cases.

Put $P=\Alb Z$ and choose a based Albanese morphism
$j_Z:Z\to P$. The resulting maps on rational Tate modules
are maps $v_t:V_tP\to V_tJ_Y$, with $V_t=T_t\otimes\Q_t$.
Only rational homology is needed here. Finite torsion in the
abelianized fundamental group maps to zero in $T_tJ_Y$.
Indeed on $Z$ the Kummer sequence gives
$H^1(Z,\Z_t(1))=T_t\Pic^0_{Z,{\rm red}}$, since the geometric
units are divisible and the N\'eron--Severi group is finitely
generated. The pullback along $j_Z$ identifies the dual
abelian variety of $P$ with $\Pic^0_{Z,{\rm red}}$. This proves
the isomorphism on rational first homology by duality.

Let $D_s$ be the normalizations of the reduced irreducible
components of $\pi^{-1}C$, with maps $\rho_s:D_s\to C$ and
$j_s:D_s\to Z$. Then
\[
             R:\prod_s J_{D_s}\longrightarrow P,
                  \qquad R_s=(j_Z j_s)_* ,
\]
is onto.
Otherwise a nonzero abelian quotient of $P$ gives a
nonconstant map $w$ from $Z$ constant on every $D_s$.
For a very ample divisor $H'$ on the quotient and the
hyperplane class $H$ cutting out $C$, we have
\[
                    (w^*H'\cdot(\pi^*H)^{d-1})>0.
\]
In fact the image by $w$ of the dense open where $\pi$ is
finite contains a dense open in the positive-dimensional
variety $w(Z)$. A general hyperplane meets this open. Its
pullback therefore has a component whose image under $\pi$ is
a divisor, and the projection formula with the ample $H$ gives
strict positivity. On the other hand the equations of $C$
pull back to a regular sequence along $\pi^{-1}C$ by flatness.
The cycle $(\pi^*H)^{d-1}$ is consequently represented by the
sum of the images of the $D_s$, with positive multiplicities,
even if $\pi^{-1}C$ is nonreduced. Each term has intersection
zero with $w^*H'$ if $w$ is constant on $D_s$. This proves
surjectivity of $R$.

Let $D:\prod_s J_{D_s}\to J_Y$ have components
$(f\rho_s)_*$. On each $V_t$ under consideration
\[
                       v_t R_t=F_Y^\beta D_t ,
\]
where $D_t$ denotes the realization of $D$.
Over $\pi^{-1}S_{\kk}$ the map induced by $v_t$ and $j_Z$
agrees with the pullback of $u_t^S$, since these homomorphisms
agree on the absolute Galois group of $\kk(Z)$, which surjects
onto the fundamental group of this normal open. Restricting to
each $D_s$ therefore gives
$v_t(R_s)_t=u_t^C(\rho_s)_{*t}=F_Y^\beta(f\rho_s)_{*t}$.
This argument uses only functoriality of the fundamental groups
on the common open. Choose a rational right inverse $R'$ of
$R$ by complete reducibility. Then $a=DR'\in\Hom^0(P,J_Y)$
satisfies $v_t=F_Y^\beta a_t$ for every indicated $t$.

Choose $N>0$ with $Na$ integral and let $z$ be the generic
value of $(Na)j_Z$ in $J_Y(\kk(Z))$. In an algebraic closure
of $\kk K$ put
\[
                    z_0=\sum_{\sigma}\sigma z ,
\]
where $\sigma$ runs over the $s_0=[\kk(Z):\kk K]$ embeddings
of the finite separable extension. The sum is Galois invariant
in a finite Galois closure and hence is a point of $J_Y(\kk K)$.
Use it as the generic value of $b$.

To check the identity, restrict to the absolute Galois group
of that closure. The Kummer map of $z$ there is
$N F_Y^{-\beta}u_t$ by the construction of $a$.
For $\sigma z$ the argument of this character is conjugated by
a lift of $\sigma$. The target Tate module is constant over
$\kk$, and the homomorphism $u_t$ on $G_{\kk K}$ is invariant
under inner conjugation. Each summand therefore gives exactly
the same map. Additivity proves \eqref{traceid} with
$n=s_0N$, independent of $t$. The difference of the two sides
on the whole group has finite image, hence vanishes in the
torsion-free module $T_tJ_Y$.
\end{proof}

We use also that a rational map into an abelian variety over
$\kk$ whose map on one $T_t$ vanishes is constant. The map is
defined off a subset of codimension at least two by properness
and normality. Restrict to smooth complete intersection curves
there. Vanishing on the function field implies vanishing on
the open, hence on each curve, by surjectivity from the generic
point. A nonconstant map of a complete curve induces a nonzero
map from its Jacobian, detected by $T_t$. Curves through two
points as in Lemma~\ref{cut} now give constancy.

\section{Eliminating the geometric contribution to degree}
Return to a surjection with constants of sizes $q_X,q_Y$ as
in Section~\ref{models}. We write $\epsilon_p\in\hZ$ for
the idempotent with support at $p$.

\begin{proposition}\label{constants}
We have $q_X=q_Y$, $d_L\alpha=d_K$ and
$\alpha(\Delta_K)=\Delta_L$.
\end{proposition}
\begin{proof}
First suppose $h\ge2$. By Proposition~\ref{degaway} the only
possible nonzero geometric image in the degree group has the
form $p^b\Z_p$. Assume it is nonzero. Choose $t_0\ne p$ and
$a\ge b$ large enough that $F_Y^{p^a\epsilon_p}$ acts trivially
on $T_{t_0}J_Y$. It acts nontrivially at some $t_1\ne p$.
Indeed the multiplier on the Weil pairing is a power of $q_Y$
and
\begin{equation}\label{inject}
 \hZ\longrightarrow\prod_{t\ne p}\Z_t^\times,\qquad
                         c\longmapsto p^c
\end{equation}
is injective, by the order of $p$ modulo $p^m-1$ for $m\ge2$.

Choose $\delta\in\Delta_K$ with
$d_L\alpha(\delta)=p^a\epsilon_p$.
For a sufficiently divisible integer $D$ put
$r_X=D/a_X$, $r_Y=D/a_Y$. Require $p^b\mid r_X$,
$p^{a+1}\mid r_Y$, and require $F_Y^{r_Y\epsilon_p}$ to
act trivially at $t_0,t_1$. Arrange also the canonical
divisor normalization of Proposition~\ref{slice} over
$\F_{p^D}$, possible by divisibility of geometric Jacobian
points. Define new finite levels by
\[
 \GG_{L^\circ}=d_L^{-1}(r_Y\hZ),\qquad
 \GG_{K^\circ}=d_K^{-1}(r_X\hZ)\cap
                         \alpha^{-1}(\GG_{L^\circ}).
\]
The full constants agree. Indeed a source element of degree
$r_X$ obtained as the $r_X$-th power of a degree-one lift
has target degree $r_Y$ away from $p$ and $p$-component
divisible by $p^b$. Multiplication by a geometric element can
make that component zero. Thus the source degree subgroup
is exactly $r_X\hZ$.

The normalized homomorphism satisfies \eqref{weak}.
The new geometric image is
$\alpha(\Delta_K)\cap P_{L^\circ}$, normal there.
Its quotient in $P_{L^\circ}$ is pro-$p$, since any lift
under the original surjection of an element of $P_{L^\circ}$
has degree supported at $p$, by Proposition~\ref{degaway}.
Use a section of the source model as in Lemma~\ref{tracelemma}
over a further extension of degree prime to $p$, if necessary.
A further common extension of degree prime to $p$ leaves
$\kk K^\circ$, its geometric Galois group and the maps on it
unchanged. The two projectors are both the identity.
Proposition~\ref{slice}
and Lemma~\ref{tracelemma} give a rational map $b_0$ with
\[
      (b_0)_{*t}= n F_Y^{-\beta} u_t \qquad(t=t_0,t_1),
\]
where we absorb the total target constant extension degree in
$\beta$, and $F_Y$ refers to the original target.

The subgroup $\GG_{K^\circ}$ is normal, and $\delta$ acts on
the geometric source field. Let $\tau$ be its birational action,
with pullback $\delta^{-1}$ so that the induced group action is
conjugation by $\delta$. To interpret this on the full
geometric Galois group choose any lift of $\delta$ fixing
$\kk$. Different lifts agree on the tower and give the same
formula after applying $u_t$. At both primes
\[
                 u_t\tau_*=F_Y^{p^a\epsilon_p}u_t .
\]
Indeed in $T_tJ_Y\rtimes\hZ$ the degree of a conjugated element
of $\alpha(\Delta_{K^\circ})$ belongs to $r_Y\Z_p$ and acts
trivially. In more detail, conjugation by $(x,r)$ takes
$(y,s)$ to $(F_Y^r y+(1-F_Y^s)x,s)$, with $s\in r_Y\Z_p$
and $r=p^a\epsilon_p$ here. At $t_0$ this says $(b_0\tau-b_0)_{*t_0}=0$. By the observation
following Lemma~\ref{tracelemma} the difference is constant,
so its effect is also zero at $t_1$. Cancelling the invertible
Frobenius operator and the nonzero integer $n$ on the rational
Tate module gives
$(F_Y^{p^a\epsilon_p}-1)u_{t_1}=0$. Surjectivity of $u_{t_1}$
contradicts the choice of $t_1$.

Thus $d_L\alpha=v d_K$ with $v\in\hZ^\times$ and the geometric
groups map onto one another. Repeat Proposition~\ref{degaway}
with this full $v$. Now for every sufficiently large $t\ne p$
the geometric image has zero degree, so no congruence condition
is needed. In the Kummer separation lemma impose its auxiliary
congruence at a different prime and use $r=p$. This gives
$a_Y v_p=a_X$ as well. In any finite replacement the constant
extension degrees on the two sides are equal by surjectivity
on geometric groups, so the computation descends. We have
$a_Yv=a_X$, forcing $a_Y=a_X$ and $v=1$ by comparison
of valuations at all primes.

For $h<2$ take an Artin--Schreier cover of genus at least two,
using a function with one pole of sufficiently large order prime
to $p$ and the different formula. For the corresponding pair
the result holds. If the two constant extension degrees are
$b_X,b_Y$, then $b_Xd_L\alpha=b_Yd_K$ on the finite-index
subgroup and hence everywhere by torsion-freeness. Surjectivity
gives $b_X=b_Y$, proving the general case.
\end{proof}

\section{From the trace to a map of function fields}\label{global}
Keep $h\ge2$, with the common constant field $k=\F_q$ from
Proposition~\ref{constants}. From now on $u_t$ denotes the
\emph{unprojected} map
\[
      G_{\kk K}\longrightarrow\Delta_K\xrightarrow{\alpha}
                       \Delta_L\longrightarrow T_tJ_Y
                       \qquad(t\ne p).
\]
It is surjective, equivariant and factors through every
$\pi_1(S_{\kk})$ as in Section~\ref{models} by the divisor
argument. We write $u_t^C$ for its restriction to a section.

\begin{lemma}\label{all}
For every such section $C$ defined over a finite extension
of $k$ there exist a nonconstant $\kk$-morphism
$f_C:C_{\kk}\to Y_{\kk}$ and $\beta_C\in\hZ$ with
\[
                    u_t^C=F_Y^{\beta_C}(f_C)_{*t}
                        \qquad(t\ne p)
\]
simultaneously.
\end{lemma}
\begin{proof}
Say $C$ is defined over $k_m$. Given a nonempty finite set
of primes $I$ away from $p$, extend both fields of constants
to $k_b$ with $m\mid b$, with the canonical divisor
normalization on $Y$ and with all the projectors at $I$ equal
to one. This is possible since the pure $\Z_p$ has finite
image at each prime. Surjectivity persists since the degree
maps agree. By Proposition~\ref{slice} the required equality
holds on $I$, absorbing $b$ into the exponent. On any one
of these primes the map commutes with the $q^m$-power
Frobenius, hence the morphism descends to $k_m$ by the
uniqueness argument in that proposition.

Up to composition with nonnegative powers of the $q$-power
Frobenius on $Y$ these $k_m$-morphisms form a finite list.
Indeed their separable degrees are bounded by
Riemann--Hurwitz, and one can remove blocks of
$[\F_q:\F_p]$ from the inseparability exponent by taking
$q$-th roots of the pullbacks of functions over $k$.
The resulting maps of bounded degree over a finite field
form a finite set, for instance by the Hilbert schemes of
their graphs. Absorb the removed powers into $\beta_C$.
Each prime imposes a closed condition on the product of this
finite set with $\hZ$. Compactness proves the result.
\end{proof}

\begin{proposition}\label{geom}
There is an embedding
\[
                 (\kk L)^\perf\hookrightarrow(\kk K)^\perf
\]
inducing the $u_t$ on the geometric unramified Tate quotients.
It is unique up to $\langle\Phi\rangle$. Here every field
embedding in the display takes $\kk$ onto $\kk$, since it
permutes each finite subfield.
\end{proposition}
\begin{proof}
For a field embedding on perfections, extend to algebraic
closures, restrict the automorphisms of the source and pass to
the geometric unramified abelian quotient of the target.
The resulting Tate map is independent of the extension.
Indeed the ambiguity is geometric conjugation, and passage
to perfections leaves absolute Galois groups unchanged. For a
linear map to $Y$ this agrees with the Kummer description
applied to the Abel image of its generic point. This follows
by pulling back the covers $[t^a]$ of $J_Y$ and recording
the translations on the fibres.

\smallskip\noindent\textit{Comparing sections.}
Apply Lemmas~\ref{all} and \ref{tracelemma} at all primes
away from $p$ using one section. Write $b,n,\beta$ for
the resulting trace data and set $W=[n]i(Y_{\kk})\subset J_Y$.
Shrink $S_{\kk}$ off the indeterminacy locus of $b$, of
codimension at least two. We may again remove all of its
finitely many constant conjugates.
For every section $C'$ in this open, Lemma~\ref{all} gives
a map $g:C'_{\kk}\to Y_{\kk}$ and $\beta'$ with
\[
                  (b|_{C'})_{*t}=
                          n F_Y^{\beta'-\beta}g_{*t}
                                \qquad(t\ne p).
\]
Here restriction is legitimate because \eqref{traceid}
on the geometric function field implies equality on the
fundamental group of the common open.

We claim $\gamma=\beta'-\beta\in\Z$. Write $b'_*:J_{C'}\to J_Y$
for the homomorphism induced by the restriction of $b$.
The rational endomorphism
\[
              \rho=\frac{b'_*g^*}{n\deg g}\in\End^0_{\kk}(J_Y)
\]
acts on every $V_tJ_Y$ as $F_Y^\gamma$ by push-pull. Thus
$\rho\rho^\dagger$ for the Rosati involution acts by $q^\gamma$
at every $t\ne p$, by the Weil pairing and continuity. The
injectivity of the Tate realization after tensoring the rational
endomorphism algebra with $\Q_t$ shows that $\rho\rho^\dagger$
is a rational scalar. Indeed extend the identity to a rational
basis and compare coefficients at one $t$. All other
coefficients must vanish in $\Q_t$, hence in $\Q$, so the
scalar is independent of the realization.

This scalar is positive
by Rosati positivity and is a unit away from $p$, hence is
$p^j$ with $j\in\Z$. By \eqref{inject},
$[k:\F_p]\gamma=j$ in $\hZ$. For $a=[k:\F_p]$ we have
$a\hZ\cap\Z=a\Z$ by reduction modulo $a$. Hence $j/a$ is
an ordinary integer and $\gamma=j/a$ by torsion-freeness.

It follows that $b(C')$ is a translate of $W$.
For $\gamma\ge0$ compare with $[n]i F_Y^\gamma g$ by
faithfulness on the Tate module. For negative $\gamma$
first compose $b$ with the corresponding positive Frobenius
power on the Jacobian and use that $W$ is defined over $k$
and Frobenius is bijective on geometric points.
In particular $b$ is nonconstant.

\smallskip\noindent\textit{Identifying the image.}
The geometric translation stabilizer of $W$ is trivial.
Indeed, lifting a stabilizing translation through $[n]$
would translate $i(Y)$ into the union of its translates
by geometric $n$-torsion. By irreducibility and the Abel
stabilizer assertion in Proposition~\ref{slice}, the lift
is itself $n$-torsion. Two distinct points of the Jacobian
thus lie on only finitely many common translates of $W$,
since the parameters lie in the intersection of two distinct
translates of $-W$. Fix two points of the open with distinct
$b$-images. By Lemma~\ref{cut} each further geometric point
of the open lies with them on a single section, allowing
any sufficiently high degree and finite field of definition.
Consequently the image of $b$ lies in a finite union of
translates of $W$. Its closure is one translate by irreducibility.

Give $W$ its reduced structure.
The finite map $[n]i:Y_{\kk}\to W$ is generically injective,
since a nonzero $n$-torsion translate of the Abel curve
intersects it in a finite set. It therefore induces a purely
inseparable extension of function fields. After removing the
translation we can invert it over the perfect closure of the
source field. This gives a linear rational map on perfections
$f:X_{\kk}^{\perf}\dashrightarrow Y_{\kk}^{\perf}$ with
$b_{*t}=n f_{*t}$. The latter equality follows by using
birational generic points and the Abel embedding, since
translations have no effect on Tate modules.

Compose $f$ on the target with the semilinear automorphism
whose pullback fixes $L$ and acts by $q^{-\beta}$-power
Frobenius on $\kk$, using profinite powers on constants.
Its action on geometric points and on Tate modules is
$F_Y^\beta$. Since $b_{*t}=n f_{*t}=nF_Y^{-\beta}u_t$, the resulting
pullback gives the desired embedding. Cancellation of $n$
uses only torsion-freeness, so the identity also holds at
primes dividing $n$.

\smallskip\noindent\textit{Uniqueness on perfections.}
For uniqueness, normalize each embedding by an integral
absolute Frobenius power so that the image of $\kk L$ lies
in $\kk K$ and is not contained in $(\kk K)^p$. This is
possible by finite generation over $\kk$ and the discrete
valuations of a nonconstant function. Indeed first clear the
$p$-power denominators of a finite set of generators. If the
image lies in $(\kk K)^p$, take its unique $p$-th roots.
Iteration stops since a nonzero order of a zero or pole of a
fixed nonconstant element cannot be divisible by all powers
of $p$. Over the perfect field $\kk$ the kernel of the
universal derivation of $\kk K$ is $(\kk K)^p$, as is seen
using a $p$-basis. This normalization
does not change the induced homomorphisms to the unramified
geometric Tate quotients, since absolute Frobenius commutes with
every field automorphism. This statement concerns the induced
group map. With roots of unity fixed, the Kummer class of a
$p$-th power is $p$ times the original class.
The two normalized maps are semilinear rational maps to the
proper curve $Y_{\kk}$, with nonzero differential at the
generic point. On a common smooth open with codimension
at least two complement they are morphisms, and equality of
the Tate maps passes to that open.

In dimension at least two fix a point where both
differentials are nonzero, after the respective scalar changes,
and prescribe a tangent line outside both kernels. Given any
further geometric point in the open, Lemma~\ref{cut} gives
a smooth complete intersection curve through these points
with that tangent line at the first point. On it both maps
are nonconstant and separable, as each differential is
nonzero at the first point.
Their restrictions agree by the semilinear uniqueness result
\cite[Lemma~9.1]{H}, since all their prime-to-$p$ Tate maps
agree. In dimension one use the same result directly.
Thus the embeddings agree on constants and the rational
maps agree on a dense set, proving uniqueness.
\end{proof}

\begin{remark}\label{normalized}
Equivalently, over $\kk$ one can prescribe the action on
constants within a single coset of $\Z$ in $\hZ$, in which
case the representative is unique on perfections.
An integral power of absolute Frobenius on $\kk$ has infinite
order unless the exponent is zero.
\end{remark}

\section{One-variable targets and finite levels}\label{levels}

\begin{proposition}\label{onevar}
The assertion about specified homomorphisms in
Theorem~\ref{towers} holds for $\trdeg_{\F_p}L=1$
and arbitrary $K$.
\end{proposition}
\begin{proof}
As before assume surjectivity. Take the cofinal system of
normal open subgroups $H_i$ of $\GG_L$ for which the fixed
field $L_i$ has smooth projective curve $Y_i$ of genus at
least two. To see cofinality, use the Artin--Schreier
construction of Proposition~\ref{constants} and take normal
closures and composita within $B$. Let $K_i$ be the fixed
field of $\alpha^{-1}H_i$ in $A$. At each level the constant
fields have the same size by Proposition~\ref{constants}.
We use the fixed copies of $\kk$ throughout. By
Proposition~\ref{geom} there are embeddings
\[
    j_i:(\kk L_i)^\perf\longrightarrow(\kk K_i)^\perf
\]
inducing the given maps on all the geometric unramified Tate
modules at that level.

For $H_j\subset H_i$, the two embeddings from $(\kk L_i)^\perf$
to $(\kk K_j)^\perf$ obtained by going around the square
give the same Tate maps. Indeed the norm associated to
$Y_j\to Y_i$ on Tate modules is induced by restriction of the
geometric Galois groups followed by projection to the compact
abelian quotient. The map on the source side is ordinary
restriction to the smaller Galois group. These operations
commute with $\alpha$. By the uniqueness proof of
Proposition~\ref{geom}, which only requires equality of
the Tate maps, the composites differ by an integral power
of absolute Frobenius.

Choose the action on $\kk$ given by any one level. Comparison
at a common refinement and Remark~\ref{normalized} let us
normalize all $j_i$ to that same action. The squares now
commute exactly. For $\gamma\in\GG_K$, compare
$\gamma j_i$ and $j_i\alpha(\gamma)$, which are defined on
the same fields by normality. They give identical Tate maps. On a geometric element $s$
the two computations before projection give
$\alpha(\gamma^{-1}s\gamma)$ and
$\alpha(\gamma)^{-1}\alpha(s)\alpha(\gamma)$, respectively,
after mapping to the tower groups. The equality follows from
the homomorphism property.
They act identically on $\kk$ since the two arithmetic actions
there agree by Proposition~\ref{constants} and the group
of constant automorphisms is abelian. Uniqueness again gives
equality. Taking the union yields \eqref{equiv}, since the fields
$L_i$ exhaust $B$ and their counterparts on the source
are all contained in $A$.

Conversely any equivariant embedding carries $L_i^\perf$
into $K_i^\perf$ by fixed fields. After adjoining $\kk$ it
has the prescribed Tate maps because the tower contains
the geometric unramified abelian quotients of every layer.
Explicitly one may extend the embedding to algebraic closures,
restrict automorphisms along it, and then project to the
tower. Equivariance gives exactly the map induced by $\alpha$.
Thus uniqueness at each layer and the common action on
constants prove uniqueness up to a single integral power.
\end{proof}

\section{Compatibility of embeddings of one-variable subfields}\label{patch}
The passage from one-variable subfields to the full field
is related to the Kummer and projective geometry argument
of Corry and Pop \cite{CP}. Here the action on the constants
of each one-variable subfield must first be synchronized.
We then recover the scalars in the field laws directly.

Now let $K,L$ have arbitrary positive transcendence degree
and take $\alpha:\GG_K\twoheadrightarrow\GG_L$.
For each nonconstant $x\in B$ put
\[
         B_x=\{z\in B:z\text{ is algebraic over }\F_p(x)\}.
\]
If $M/L$ is finite in $B$ and contains $x$, let
$R_x=M\cap B_x$, and let $N$ be the field of
$\alpha^{-1}\Gal(B/M)$ in $A$. Thus $R_x$ depends also on
$M$. It is a one-variable function field, since the relative
algebraic closure of $\F_p(x)$ in a finitely generated
extension is finite.

The field $B_x$ is solvably closed. A finite solvable Galois
extension becomes trivial upon adjoining $B$ and hence is
already in $B_x$ by relative algebraic closedness. The extension
$B_x/R_x$ is Galois and restriction gives a surjection
$\Gal(B/M)\to\Gal(B_x/R_x)$. Indeed $B_x$ is stable under
$\Gal(B/M)$, and the compact image has fixed field $R_x$.
In detail, the orbit of $z\in B_x$ under $\Gal(B/M)$ is
finite and consists of elements of $B_x$. The monic polynomial
with these distinct roots has coefficients in $M\cap B_x$.
It is separable and splits in $B_x$. This proves Galoisness
without a perfectness assumption on $R_x$. The restriction
image is closed by compactness, hence is the full group by
its fixed field. Apply Proposition~\ref{onevar}
to the composite
\[
       \Gal(A/N)\twoheadrightarrow\Gal(B/M)
                          \twoheadrightarrow\Gal(B_x/R_x).
\]
We obtain an equivariant embedding
$j_x:B_x^\perf\hookrightarrow A^\perf$, unique up to
$\langle\Phi\rangle$. Its class is independent of $M$ by
comparison in a compositum. It is the same class for any two
algebraically dependent nonconstant $x,y$: take $M$ containing
both, so $B_x=B_y$ and $R_x=R_y$. In the compositum
comparison the same embedding is equivariant for the smaller
source subgroup and sends the new base into its counterpart
by taking fixed points, which is exactly the uniqueness
hypothesis in Proposition~\ref{onevar}. Moreover the full constants
of $R_x$ and $M$ coincide. Proposition~\ref{constants}
applied to the displayed composite shows that at every
finite level $M$ the degree maps for $N,M$ agree and the
geometric map $\Delta_N\to\Delta_M$ is surjective.
Indeed restriction from $M$ to $R_x$ acts identically on
the common constant extension, and $\Gal(A/N)\to\Gal(B/M)$
is surjective. A lift of any geometric element of the latter
group must then have degree zero.

\begin{lemma}\label{sync}
If $j_x$ acts on $\kk$ by $p^{s_x}$-power Frobenius,
$s_x\in\hZ$, the class of $s_x$ in $\hZ/\Z$ is independent
of the nonconstant element $x$.
\end{lemma}
\begin{proof}
Fix a finite level $M$ containing the elements under
consideration. For each $t\ne p$ use the geometric Kummer
characters $\kappa_t$ with values in $\Z_t(1)$, identifying
roots of unity by the two chosen copies of $\kk$.
All required roots are in the perfected towers, since the
constants are present and the top fields are solvably closed.
More explicitly $B_x$ contains $\kk$ and every successive
$t$-power root of $x$ by cyclic Kummer theory. For a perfected
element on the source first take a suitable $p$-power, adjoin
the required $t$-power roots inside $A$ and use uniqueness
of $p$-power roots in $A^\perf$.

Applying equivariance to successive $t$-power roots of $x$
in $B_x$ gives on $\Delta_N$
\begin{equation}\label{kummer}
       \alpha^*\kappa_t(x)=p^{-s_x}\kappa_t(j_x(x)),
                         \qquad j_x(x)\in N^\perf .
\end{equation}

On any normal projective model of the geometric function
field $\kk N$, divisors of elements of $(\kk N)^\perf$
have coefficients in $\Z[1/p]$, defined by clearing a
$p$-power. A $\Z_t$-linear relation among finitely many
geometric Kummer characters gives the same relation among
these divisors over $\Z_t$. Indeed reduce modulo $t^a$ and
choose integral representatives of the coefficients.
A $t^a$-th root of the resulting product is fixed by the
geometric group and lies in $(\kk N)^\perf$. Every coefficient
of its product divisor is therefore divisible by $t^a$
in $\Z[1/p]$. Let $a$ tend to infinity. The same argument
holds on the target. In particular multiplicatively independent
elements modulo $\kk^\times$ have linearly independent Kummer
characters over $\Q_t$, since their divisors are independent
over $\Q$. Here we use that a function with zero divisor on
a normal projective model is constant.

Take $x,y$ multiplicatively independent modulo constants and put
$z=xy$. By geometric surjectivity, \eqref{kummer} and
divisor detection, $D_x=\operatorname{div}(j_x(x))$ and
$D_y=\operatorname{div}(j_y(y))$ are independent over $\Q$.
Indeed any rational dependence, cleared of denominators,
would make a product constant, contradicting independence of
the pulled back characters. Equation~\eqref{kummer} gives
\[
               D_z=p^{s_z-s_x}D_x+p^{s_z-s_y}D_y
                             \qquad\text{over every }\Q_t,\quad t\ne p .
\]
Choose two prime divisors on which the two columns $D_x,D_y$
have nonzero determinant. All three columns have entries in
$\Z[1/p]$ independent of $t$. Inverting this same rational
two-by-two matrix shows that each coefficient is one rational
number, the same at all $t\ne p$.

All these numbers are units away from $p$, hence signed
powers of $p$. If $p^u=\pm p^a$ at all these places with
$u\in\hZ$ and $a\in\Z$, squaring and using \eqref{inject}
gives $2(u-a)=0$. Thus $u=a$, since $\hZ$ is torsion-free.
Apply this to $s_z-s_x$ and $s_z-s_y$. Multiplicatively dependent pairs are already
algebraically dependent. This proves the lemma.
\end{proof}

Normalize every $j_x$ to one constant action $\sigma$ as in
Lemma~\ref{sync}. Define $T:B\to A^\perf$ by $T(x)=j_x(x)$
for nonconstant $x$, and $T(c)=\sigma(c)$ on $\kk$.
On every $B_x$ it is a field embedding by uniqueness
after normalization. For nonzero elements write $\sim$ for
equality modulo $\kk^\times$. Equation~\eqref{kummer} now
gives
\begin{equation}\label{prod}
                 T(xy)\sim T(x)T(y)
\end{equation}
by divisor detection at a common finite level, including
the case of constant product. Also $T(x)\sim T(y)$ implies
$x\sim y$, by applying this to $x/y$ and observing that a
nonconstant element stays nonconstant. Hence $T$ is injective,
using its known compatibility with scalars.

We remove the constants in \eqref{prod}. Let $x,y$ be
algebraically independent over $\kk$ and put $X=T(x)$,
$Y_0=T(y)$. Then $1,X,Y_0$ are linearly independent over
$\kk$. Otherwise $Y_0$ would equal $T(ax+b)$ for suitable
constants $a,b$, contrary to injectivity. By applying
\eqref{prod} to $y(x/y+1)$ and using the exact field law on
$B_{x/y}$ we obtain
\[
                      T(x+y)=a'X+b'Y_0
\]
for nonzero constants $a',b'$. Applying this observation
also to $(x+1,y)$ and $(x,y+1)$ gives
\[
  a'X+b'Y_0+1=T(x+y+1)
       =c(X+1)+dY_0=eX+f(Y_0+1).
\]
Independence forces $a'=b'=1$.

Algebraically dependent pairs
already satisfy additivity. Write $T(xy)=aXY_0$ and
$T(x(y+1))=bX(Y_0+1)$ by \eqref{prod}. Additivity gives
$aXY_0+X=bX(Y_0+1)$, hence $a=b=1$. This proves
multiplicativity for independent pairs and thus for all pairs.

For $\gamma\in\GG_K$, conjugating the construction for $x$
gives the embedding $\gamma j_x\alpha(\gamma)^{-1}$ on the
field associated to $\alpha(\gamma)x$, with the conjugated
finite levels. It has the same constant action since source
and target have identical degree maps. Normalized uniqueness
gives $T(\alpha(\gamma)x)=\gamma T(x)$. Extension to
perfections is unique. Conversely any equivariant embedding
restricts to the one-variable embeddings at every finite
level and so differs from this one by a single integral
power of Frobenius. This proves the assertion of
Theorem~\ref{towers} for specified homomorphisms.

\section{Outer homomorphisms and prosolvable quotients}
For an embedding $L^\perf\hookrightarrow K^\perf$, its
restriction to $L$ lands in $K$ after composing with a
sufficiently large absolute Frobenius power in positive
characteristic, by finite generation. Extend to algebraic
closures, obtaining $\widetilde j$. Put
$E=K\cap\widetilde j(\ol L)$, a finite extension of
$\widetilde j(L)$ by finite generation.
Then $K^\perf\cap\widetilde j(\ol L)=E^\perf$, by taking
$p$-powers in positive characteristic. The image under
restriction is compact and its fixed field corresponds to
$E^\perf$, finite over $\widetilde j(L^\perf)$. Hence this
homomorphism is open.
Different choices differ by target conjugation. An integral
absolute Frobenius power commutes with every automorphism and
has no effect on this construction. The existence and uniqueness
for specified homomorphisms proved above, taking separable
closures as the top fields in positive characteristic, therefore
give Theorem~\ref{absolute}.

The maximal prosolvable extension is solvably closed.
Indeed any finite solvable Galois extension of it descends
with its group action to a finite solvable Galois extension
of a finite solvable Galois layer, by finite presentation.
The normal closure of that extension over the bottom field
is solvable by taking the compositum of its finitely many
conjugates over the intermediate layer. Hence the original
extension is trivial. An open homomorphism on absolute Galois
groups induces an open one on maximal prosolvable quotients.
Equivalently, an extension of the field embedding to algebraic
closures sends the perfected maximal prosolvable extension
into its counterpart, since the composite of the source group
with the target prosolvable quotient kills the source
prosolvable residual subgroup. Applying the specified version
of Theorem~\ref{towers} to these fields gives the claimed
bijection on prosolvable quotients.

\section*{AI use declaration}
OpenAI's ChatGPT contributed to the additive character argument
in Section~2, the restriction of cohomology to curves in
Sections~3--4, the trace and comparison at two primes in
Sections~5--6, and the construction and descent of field
embeddings by geometric and Kummer methods in Sections~7--10.
ChatGPT and Codex were used in drafting and revising the text,
checking arguments and locating references.


\begin{thebibliography}{99}

\bibitem{H}
S.~Chen,
\emph{Open homomorphisms of arithmetic fundamental groups
of curves and function fields over finite fields},
companion manuscript, 29 December 2026, revised 2 January 2027.

\bibitem{CP}
S.~Corry and F.~Pop, \emph{The pro-$p$ Hom-form of the
birational anabelian conjecture}, J. Reine Angew. Math.
\textbf{628} (2009),
\href{https://doi.org/10.1515/CRELLE.2009.020}{121--127}.

\bibitem{dJ}
A.~J.~de Jong, \emph{Smoothness, semi-stability and alterations},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{83} (1996),
\href{https://doi.org/10.1007/BF02698644}{51--93}.

\bibitem{WeilII}
P.~Deligne, \emph{La conjecture de Weil, II},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{52} (1980),
\href{https://doi.org/10.1007/BF02684780}{137--252}.

\bibitem{FH}
W.~Fulton and J.~Hansen, \emph{A connectedness theorem for
projective varieties, with applications to intersections and
singularities of mappings}, Ann. of Math. (2) \textbf{110}
(1979), \href{https://doi.org/10.2307/1971249}{159--166}.

\bibitem{Goel}
D.~Goel, \emph{The Brauer--Manin obstruction explains every
failure of the Hasse principle for curves of genus at least two
over global function fields}, preprint (2026),
\href{https://hexagonmath.org/pdf/2612.04116v2}{Hexagon 2612.04116v2},
\href{https://doi.org/10.5281/zenodo.25569071}{Zenodo 25569071}.

\bibitem{GoelMeta}
D.~Goel, \emph{The maximal metabelian Galois group determines a
global function field: a Jacobian-theoretic proof}, preprint (2026),
\href{https://hexagonmath.org/pdf/2612.04537v2}{Hexagon 2612.04537v2},
\href{https://doi.org/10.5281/zenodo.25570593}{Zenodo 25570593}.

\bibitem{GoelPV}
D.~Goel, \emph{The Poonen--Voloch (2010) conjecture proven over
global function fields}, preprint (2026),
\href{https://hexagonmath.org/pdf/2612.05104v2}{Hexagon 2612.05104v2}.

\bibitem{Hoshi}
Y.~Hoshi, \emph{Homomorphisms of global solvably closed Galois
groups compatible with cyclotomic characters},
Tohoku Math. J. (2) \textbf{77} (2025),
\href{https://doi.org/10.2748/tmj.20230414}{17--32}.

\bibitem{Hoshi2}
Y.~Hoshi, \emph{A note on open homomorphisms between global
solvably closed Galois groups}, Kodai Math. J. \textbf{49}
(2026), \href{https://doi.org/10.2996/kmj49104}{63--79}.

\bibitem{KL}
N.~M.~Katz and S.~Lang, \emph{Finiteness theorems in geometric
classfield theory}, with an appendix by K.~A.~Ribet,
Enseign. Math. (2) \textbf{27} (1981),
\href{https://doi.org/10.5169/seals-51753}{285--319}.

\bibitem{M}
S.~Mochizuki, \emph{The local pro-$p$ anabelian geometry of
curves}, Invent. Math. \textbf{138} (1999),
\href{https://doi.org/10.1007/s002220050381}{319--423}.

\bibitem{Neu}
J.~Neukirch, \emph{Kennzeichnung der $p$-adischen und der
endlichen algebraischen Zahlk\"orper}, Invent. Math.
\textbf{6} (1969),
\href{https://doi.org/10.1007/BF01425420}{296--314}.

\bibitem{NeuB}
J.~Neukirch, \emph{Kennzeichnung der endlich-algebraischen
Zahlk\"orper durch die Galoisgruppe der maximal aufl\"osbaren
Erweiterungen}, J. Reine Angew. Math. \textbf{238} (1969),
\href{https://doi.org/10.1515/crll.1969.238.135}{135--147}.

\bibitem{OpenAI}
OpenAI, \emph{Open homomorphisms of global solvably closed
Galois groups}, \href{https://github.com/openai/math/blob/main/preprints/Open-Homomorphisms-of-Global-Solvably-Closed-Galois-Groups-October-5-2026/open-homomorphisms-solvably-closed-galois-groups.pdf}{OpenAI Math Release},
5 October 2026.

\bibitem{Pop}
F.~Pop, \emph{On Grothendieck's conjecture of birational
anabelian geometry}, Ann. of Math. (2) \textbf{139} (1994),
\href{https://doi.org/10.2307/2946630}{145--182}.

\bibitem{Pop02}
F.~Pop, \emph{The birational anabelian conjecture revisited},
\href{https://www2.math.upenn.edu/~pop/Research/files-Res/finit-mf.pdf}{manuscript},
October 2002, 1--47.

\bibitem{ST11}
M.~Sa\"idi and A.~Tamagawa, \emph{On the Hom-form of
Grothendieck's birational anabelian conjecture in positive
characteristic}, Algebra Number Theory \textbf{5} (2011),
\href{https://doi.org/10.2140/ant.2011.5.131}{131--184}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/0BUB}{Tag 0BUB} and
\href{https://stacks.math.columbia.edu/tag/0BMB}{Tag 0BMB}.

\bibitem{Tsu}
S.~Tsujimura, \emph{A higher dimensional generalization of
Uchida's Hom conjecture},
\href{https://www.kurims.kyoto-u.ac.jp/~stsuji/Higher\%20dimensional\%20Uchida.pdf}{preprint},
27 October 2026.

\bibitem{U76}
K.~Uchida, \emph{Isomorphisms of Galois groups},
J. Math. Soc. Japan \textbf{28} (1976),
\href{https://doi.org/10.2969/jmsj/02840617}{617--620}.

\bibitem{U77}
K.~Uchida, \emph{Isomorphisms of Galois groups of algebraic
function fields}, Ann. of Math. (2) \textbf{106} (1977),
\href{https://doi.org/10.2307/1971069}{589--598}.

\bibitem{U81}
K.~Uchida, \emph{Homomorphisms of Galois groups of solvably
closed Galois extensions}, J. Math. Soc. Japan \textbf{33}
(1981), \href{https://doi.org/10.2969/jmsj/03340595}{595--604}.
\end{thebibliography}
\end{document}